\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Recovering ground-state patterns in the Gaussian Edwards-Anderson model under vanishing noise},
pdfauthor={Yan Ru Pei},
pdfkeywords={Edwards-Anderson model, ground-state pairs, periodic metastate, disorder noise, Hermite expansion}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Recovering ground-state patterns in the Gaussian\\ Edwards-Anderson model under vanishing noise}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25768625}{\nolinkurl{https://doi.org/10.5281/zenodo.25768625}}}
\date{December 29, 2026\releaseDOI}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cE}{\mathcal E}
\begin{document}
\maketitle
\begin{abstract}
In the zero-field Gaussian Edwards--Anderson model on periodic cubes of side \(L\) in dimension \(d\ge 2\), we perturb the couplings by Ornstein--Uhlenbeck noise and observe the ground-state bond products. Suppose the noise time \(u\) tends to zero and \(u(\log L)^\eta\to\infty\) for some \(0<\eta<1/(1+\log_2(d+2))\). For each fixed window, the conditional pattern probabilities given the original couplings converge in mean square to those of the unperturbed periodic metastate. For windows of radius \(b\) with \(b^d=o(u(\log L)^\eta)\), the conditional laws converge to each other in expected total variation when we apply the same noise time to both systems. We also obtain a uniform mean-square estimate for deterministic tests on larger windows. The proof bounds the information that boundary spins can convey about isolated groups of couplings in the Hermite expansion of a pattern.
\end{abstract}

\section{Conditional pattern probabilities}

Once the Gaussian couplings on a finite torus are known, the ground
state is determined up to a global spin flip. In infinite volume a
probability law on ground-state pairs enters even after one conditions
on the couplings. How can one recover the probabilities of this law
from a single volume? Kuang~\cite{Kuang} proposed adding fresh Gaussian
noise to the couplings and solving again. We give a quantitative
comparison that works for noise times as small as inverse powers of
\(\log L\) and permits the observation window to grow.

The question of how many pairs the law supports in dimension three is
\href{https://openrsi.foundation/openrsi-physics/\#commons/p/PC-008530}{Physics Commons PC-008530}~\cite[version 2026.12.16]{PC}.
Our results concern the recovery of a distribution that may assign
weight to more than one pair. They leave its support size undetermined.

\subsection{The experiment}

Let \(d\ge2\) be fixed and \(L\ge3\) an integer. On
\(\T_L^d=(\Z/L\Z)^d\) take the zero-field nearest-neighbor model with
independent standard Gaussian couplings. A ground configuration
\(\sigma\in\{-1,1\}^{\T_L^d}\) maximizes
\[
 F_J(\sigma)=\sum_{e=vw}J_e X_e(\sigma),
 \qquad X_e(\sigma)=\sigma_v\sigma_w .
\]
Two distinct vectors of bond products have different scores almost
surely, by Gaussian nondegeneracy and finiteness. By connectivity the
maximizers form a pair \(\{\sigma,-\sigma\}\). We denote their vector
of bond products by \(X^{(L)}\).

Index each edge by its tail \(z\) and a positive coordinate direction
\(i\), so that its head is \(z+e_i\). Couple the torus to a field \(J\)
of independent standard Gaussians on the edges of \(\Z^d\). Use the
coordinates \((z,i)\) whose tails are in the centered domain
\[
 \{-\lfloor L/2\rfloor,\ldots,\lceil L/2\rceil-1\}^d
\]
also for the edges that wrap around. Distances are sup distances,
periodic on the torus. For an edge we use the location of its tail.

In infinite volume a ground configuration admits no finite change
that increases the score on the affected edges. Let \(\kappa_J\) be
the conditional law of a ground-state pair given \(J\) under a joint
law invariant under simultaneous translations. Such a joint law exists
and is unique for the prescribed disorder marginal
\cite[Theorem~1]{stationary}. We recall the proof in
Section~\ref{sec:stationary}. In particular the translation-covariant
periodic metastate of PC-008530 gives this kernel.

Write \(W_b=[-b,b]^d\cap\Z^d\) for the observation window, with integer
radius \(b\ge1\). A pattern consists of the products on all edges with
both endpoints in \(W_b\). For a real function \(f\) of the pattern put
\[
 f_L(J)=f(X^{(L)}),\qquad f_\infty(J)=\kappa_J(f).
\]
For \(u\ge0\) and an independent copy \(Z\) of the Gaussian field let
\[
 J^u=e^{-u}J+\sqrt{1-e^{-2u}}\,Z,\qquad
 T_u h(J)=\E[h(J^u)\mid J].
\]
Thus \(T_u f_L\) averages the periodic answer over the added noise,
while \(T_u f_\infty\) averages the kernel at the perturbed
infinite-volume disorder. Denote the two random pattern laws, conditional
on \(J\), by \(\mu_{L,b}^u\) and \(\mu_{\infty,b}^u\), respectively.
In particular \(\mu_{\infty,b}^0\) is the pattern marginal of \(\kappa_J\).

\subsection{Comparison and recovery}

Unless a base is indicated, logarithms are natural. Write
\[
 \cE(L,b,u)=
 \sup_{|f|\le1}\E\big|T_u f_L(J)-T_u f_\infty(J)\big|^2 .
\]
The supremum runs over deterministic functions. Each test may depend
on the parameters, and must be chosen before seeing the disorder.

\begin{theorem}[Finite-volume comparison]\label{th:comparison}
Fix \(\lambda>d\) and put \(a=\log_2(\lambda+2)\). There are constants
\(c,C>0\) depending only on \(d,\lambda\) such that for all sufficiently
large \(L\), all \(b+2\le D_L=\lfloor L^{1/(4d)}\rfloor\), all integers
\(k\ge1\) and all \(u\ge0\),
\begin{equation}\label{eq:comparison}
 \cE(L,b,u)\le C\left[
 \exp\left\{ C k\log(C(k+b))-c\frac{\log L}{k^a}\right\}
 +\sqrt{k}\,L^{-3/8}+e^{-2uk}\right].
\end{equation}
\end{theorem}

\begin{corollary}[Fixed and growing windows]\label{cor:windows}
Assume
\begin{equation}\label{eq:regime}
 0<\eta<\frac{1}{1+\log_2(d+2)},\qquad
 u=u_L\longrightarrow0,\qquad u(\log L)^\eta\longrightarrow\infty .
\end{equation}
Choose \(\lambda>d\) close enough to \(d\) that \((1+a)\eta<1\).
\begin{enumerate}
\item For fixed \(b\) and every pattern \(s\),
\[
 \mu_{L,b}^u(s)\ \longrightarrow\ \mu_{\infty,b}^0(s)
 \quad\text{in }L^2(J).
\]
For any fixed number of independent noises given \(J\), the conditional
joint pattern probabilities converge in the same sense to those for
independent samples from \(\kappa_J\) given \(J\).
\item For \(b=b_L\) with
\(\log(b+2)=o((\log L)^{1-(1+a)\eta})\), we have
\(\cE(L,b,u)\to0\).
\item If \(b^d=o(u(\log L)^\eta)\), then
\[
 \E\|\mu_{L,b}^u-\mu_{\infty,b}^u\|_{\TV}\longrightarrow0
\]
and the distance also tends to zero in mean square. Here total
variation is half the sum of the absolute differences of the
probabilities.
\end{enumerate}
\end{corollary}

In the last two assertions the noise time on the infinite side is
the same as on the torus. The distinction between the two assertions
is the order of optimization and averaging. Total variation permits
the event to depend on the disorder. For \(d=3\) any
\(u=(\log L)^{-\nu}\) with \(0<\nu<1/(1+\log_2 5)\) satisfies
\eqref{eq:regime} for a suitable \(\eta>\nu\).
For example, with \(d=3\), \(\eta=1/4\) and \(u=(\log L)^{-1/10}\),
part~3 compares the entire conditional laws at
\(b=\lfloor(\log L)^{1/30}\rfloor\). Indeed \(b^3\le(\log L)^{1/10}\)
while \(u(\log L)^\eta=(\log L)^{3/20}\).

\subsection{Prior comparisons and the main step}

For the three-dimensional periodic model, Feng-Yuan Kuang's
\href{https://github.com/OpenRSI-Foundation/physics-commons/issues/8938}{Physics Commons submission \#8938}~\cite[\S\S 1--3]{Kuang}
proves fixed-window recovery when \(u\to0\) and
\(u\log\log L\to\infty\). Kuang also identifies the support count
through ordered limits of pattern counts. The proof compares the
periodic optimizer with one in a cube with fixed exterior spins.
A Hermite term of degree at most \(k\) involves at most \(k\) couplings,
so it misses one of \(k+1\) disjoint annuli around the window.
Kuang's annulus estimate~\cite[\S2, (2)]{Kuang} is uniform over
products inside the starting radius. Although his statement fixes the
window, his bounds also leave room for slowly growing windows at his
noise scale if both sides retain the smoothing. In particular, the
logarithm of the final radius in his recurrence is bounded by
\(O(3^{k+1}\log(k+b+2))\) when starting at radius \(b\). This still
permits growing \(b\) with \(k\) a small multiple of \(\log\log L\).
At the inverse powers of \(\log L\) above, even \(u\log\log L\)
tends to zero.

For individual bonds in free boxes, Pei~\cite[Lemma~2 and Theorems~3--4]{link}
obtained spatially averaged prediction bounds with the larger power
\(\log_d 2\). There the bond expectation is a derivative of a common
energy potential. Differentiation at different couplings relates the
same coefficient to observations at different locations. An arbitrary
product of bonds need not be such a derivative.

Two other comparisons involve different limits. For unperturbed
periodic boxes of odd side, Pei~\cite[\S3.3]{queries} proves
convergence of the joint probability of a fixed pattern and any fixed
disorder event. Here we estimate a conditional probability in norm,
after perturbation. For multiple systems at fixed positive temperatures,
Pei~\cite[Theorem~1]{averages} treats spatial averages of bounded local
tests in free boxes at fixed nonsingular disorder correlations.

Our main step is to surround an isolated group of couplings wherever
it occurs in the expansion. We bound how much the exterior can learn
about that group through the spins at the boundary of the surrounding
cube. A covariance estimate lets us sum over all arrangements of the
remaining couplings at once. A tree built in order of increasing
distance then controls how many relative positions of the isolated
group need to be counted. Together these steps give a spatial estimate
for every spin product invariant under a global flip. We first show how
the estimate enters the comparison, then prove it and deduce the
limits.

\section{Gaussian estimates and the limiting law}

\subsection{Gauge changes and Hermite coefficients}\label{sec:gauge}

For a nonempty even-cardinality set \(A\subset W_b\), let
\[
 f_x=\prod_{v\in x+A}\sigma_v
\]
at the torus optimum. Pairing up the sites and joining each pair by
a path inside the window writes \(f_x\) as a product of bond variables.
We use \(f_0\) for this character on the torus, and \(f_\infty\)
for its conditional mean at the origin in infinite volume. The
dependence of \(f_0\) on \(L\) is implicit.

For a finite multi-index \(\gamma=(\gamma_e)\) of nonnegative integers
let \(H_\gamma\) be the product of the normalized probabilists'
Hermite polynomials in the indicated coordinates. We regard
\(\gamma_e\) as the number of marks at edge \(e\),
\(|\gamma|=\sum_e\gamma_e\) as its degree and
\(\partial\gamma\) as the set of vertices incident to an odd number
of marks. The support consists of the edges with at least one mark.
The polynomials form an orthonormal basis for the Gaussian field, with
coefficients \(\widehat h(\gamma)=\E[h(J)H_\gamma(J)]\).
The multiplier of \(T_u\) at \(\gamma\) is \(e^{-u|\gamma|}\), as
follows by averaging the one-dimensional generating function
\(\exp(tJ_e-t^2/2)\) and taking products.

The sign change used by Chatterjee~\cite[Lemma~1]{Chatterjee} to
restrict the Hermite support of a two-spin product gives the following
parity rule. Set \(K_e=J_e X^{(L)}_e\). Then
\begin{equation}\label{eq:parity}
 \widehat f_x(\gamma)=
 \begin{cases}
 \E H_\gamma(K),&\partial\gamma=x+A,\\
 0,&\partial\gamma\ne x+A.
 \end{cases}
\end{equation}
Indeed, any vertex signs \(\xi_v\) act on \(J_{vw}\) by the factor
\(\xi_v\xi_w\) and on spins by \(\xi_v\), taking optimizers to
optimizers and preserving the law of \(J\). The integrand for
\(\widehat f_x(\gamma)\) is odd under a sign change at a vertex
of the symmetric difference of the two sets. Moreover,
\[
 H_\gamma(K)=H_\gamma(J)\prod_{v\in\partial\gamma}\sigma_v
\]
by parity of the Hermites. This proves the first case too. In
particular, a \emph{closed} index, meaning \(\partial\gamma=\varnothing\),
has \(H_\gamma(K)=H_\gamma(J)\) pointwise. For every index the absolute
values agree.

\subsection{Fixed exterior spins}

Here we give the Gaussian ground-state version of the pinned comparison
in Pei~\cite[Theorem~2 and \S3]{stationary} and
Kuang~\cite[\S1]{Kuang}. For a cube \(P\) of side \(R\) let \(B\)
consist of all edges meeting \(P\), and fix the spins \(\tau\) at
the exterior neighbors of \(P\). Maximize the score on \(B\) over
the interior spins, denoting the solution by \(\sigma^\tau\) and
the transformed couplings by \(K^\tau_e=J_e X_e(\sigma^\tau)\).
Distinct interior assignments give distinct vectors of products
because the pins are fixed. The optimizer is almost surely unique
simultaneously for every choice of pins.

For each particular assignment, gauge all its spins and the pins to
plus. The coordinate sign changes take its region of optimality onto
the cone where all plus maximizes with plus pins. This cone is convex,
being an intersection of linear half-spaces. The density and volume
element of the Gaussian measure are unchanged. Thus \(K^\tau\) has
the Gaussian law conditioned on this cone, independent of the choice
of \(\tau\), and the interior spins are independent fair signs
independent of \(K^\tau\). On the torus the argument with one assignment
per pair gives the Gaussian law conditioned on the corresponding
all-plus cone for \(K\).

Let \(\mu\) be either conditioned law or the full standard Gaussian.
We need two bounds, uniform in the dimension of this Gaussian vector.
For a polynomial \(g\) and \(p\ge2\),
\begin{equation}\label{eq:moment}
 \Var_\mu g\le\E_\mu|\nabla g|^2,\qquad
 \|g-\E_\mu g\|_{L^p(\mu)}
 \le Cp\big\|\,|\nabla g|\,\big\|_{L^p(\mu)} .
\end{equation}
For a function of Euclidean Lipschitz constant \(M\),
\begin{equation}\label{eq:mgf}
 \E_\mu e^{t(g-\E_\mu g)}\le e^{t^2M^2}\qquad(t\in\mathbb R).
\end{equation}

We give the details since derivatives below are taken in the
transformed coordinates. We use the midpoint Pr\'ekopa--Leindler
inequality~\cite[Theorem~3]{PL}. For nonnegative integrable functions
satisfying \(h((x+y)/2)\ge\sqrt{f(x)g(y)}\), it gives
\(\int h\ge\sqrt{\int f\int g}\). Write \(\rho\) for the density
of \(\mu\). Convexity of its support and the Gaussian factor give,
at \(m=(x+y)/2\),
\[
 \sqrt{\rho(x)\rho(y)}\le \rho(m)e^{-|x-y|^2/8}.
\]
First take a smooth compactly supported function \(g\) with Hessian
norm bounded by \(B_0\). For \(|t|B_0<1\), Taylor expansion at \(m\)
bounds the geometric mean of \(\rho(x)e^{tg(x)}\) and
\(\rho(y)e^{-tg(y)}\) by
\[
 \rho(m)\exp\left\{\frac{t^2|\nabla g(m)|^2}{2(1-|t|B_0)}\right\}.
\]
Indeed the extra exponent is bounded by the maximum over \(v=x-y\)
of \(-(1-|t|B_0)|v|^2/8+t\nabla g(m)\cdot v/2\).
The integral inequality and the coefficients at order \(t^2\) give
the variance bound in \eqref{eq:moment}. Smooth cutoffs pass it to
polynomials by Gaussian integrability.

Center \(g\), put \(m_p=\|g\|_{L^p(\mu)}\) and
\(G_p=\|\,|\nabla g|\,\|_{L^p(\mu)}\). Apply the variance bound to
\(|g|^{p/2}\) by smooth approximation and use H\"older's inequality to obtain
\[
 m_p^p\le m_{p/2}^p+\tfrac14 p^2 m_p^{p-2}G_p^2 .
\]
For \(m_p>0\), division by \(m_p^{p-2}\) and \(m_{p/2}\le m_p\)
give \(m_p^2\le m_{p/2}^2+p^2 G_p^2/4\). Iterating until the exponent
is at most two, then using the variance bound and monotonicity of norms,
proves \eqref{eq:moment}. The case \(m_p=0\) is immediate.

For \eqref{eq:mgf} use \(|g(x)-g(y)|\le M|x-y|\) in the midpoint
argument. The extra exponent is at most \(t^2 M^2/2\).
Square the integral inequality and use Jensen's inequality for the
opposite tilt. This also gives, with \(m_g\) the common expectation
of \(g(K^\tau)\) over the disorder at any fixed pins,
\begin{equation}\label{eq:pins}
 \E\max_\tau |g(K^\tau)-m_g|\le C_d M R^{(d-1)/2}.
\end{equation}
There are \(\exp(O_d(R^{d-1}))\) choices of pins. Sum the exponential
bounds for both signs over these choices and optimize in \(t\).
An optimizer on a larger graph can choose pins depending on the
couplings and still obey this bound.

For later use, every polynomial \(Q\) of degree at most \(q\) in
independent standard Gaussians satisfies
\begin{equation}\label{eq:polynomial}
 \|Q\|_p\le(1+Cp\sqrt q)^q\|Q\|_2\qquad(p\ge2).
\end{equation}
For \(q=0\) this holds with factor one. Apply \eqref{eq:moment} on
the full space to \(Q\), bound its mean by \(\|Q\|_2\), and use
\[
 \big\|\,|\nabla Q|\,\big\|_p^2\le\sum_i\|\partial_i Q\|_p^2,
 \qquad \sum_i\|\partial_i Q\|_2^2\le q\|Q\|_2^2 .
\]
The first follows from the triangle inequality in \(L^{p/2}\), the
second from \(\partial_i H_\gamma=\sqrt{\gamma_i}H_{\gamma-\delta_i}\)
for \(\gamma_i>0\). Induction applied to each derivative proves
\eqref{eq:polynomial}. For a single \(H_\gamma(K)\) we can use
\eqref{eq:polynomial} by the absolute-value identity in
Section~\ref{sec:gauge}.

\subsection{The stationary law of one sample}\label{sec:stationary}

We recall the argument of Pei~\cite[Theorem~1 and \S4]{stationary}
for ground-state pairs, in the form used by Kuang~\cite[\S1]{Kuang}.
Take a bounded local test of disorder and bond products, uniformly
Lipschitz in the disorder for each pattern. Sum its translates over
the \(N\asymp_d R^d\) anchors in the central half of \(P\), taking
\(R\) large enough that each test uses only internal edges.
At fixed pins write the sum as \(S^\tau\) and its expectation as
\(m_R\), independent of \(\tau\) by the gauge representation.

Given \(K^\tau\), the sum depends on independent fair interior signs
through the products and \(J_e=K^\tau_e X_e(\sigma^\tau)\).
Each sign affects boundedly many terms, each by a bounded amount,
with constants depending on the fixed test. Revealing the signs
successively gives a centered conditional exponential moment at most
\(\exp(Ct^2R^d)\). Indeed, a centered martingale increment of
conditional range of length \(r\) has conditional log moment at most
\(t^2r^2/8\), by bounding the tilted variance by \(r^2/4\).
The conditional mean is \(O(R^{d/2})\)-Lipschitz in \(K^\tau\) since
each coordinate occurs in boundedly many tests, and Cauchy--Schwarz
over the translates gives this bound uniformly over the signs.
Equation~\eqref{eq:mgf} therefore gives
\(\E e^{t(S^\tau-m_R)}\le \exp(Ct^2R^d)\).
The same maximum argument as in \eqref{eq:pins} yields
\[
 \E\max_\tau|S^\tau-m_R|\le C R^{d-1/2}.
\]

Any ground configuration restricts to the pinned optimizer for its
own exterior spins. Under a stationary joint law the expected sum
at those pins is \(N\) times the expectation of the original test.
Hence that expectation is within \(O(R^{-1/2})\) of \(m_R/N\)
for every such law. Sending \(R\) to infinity proves uniqueness,
since these tests determine the joint law of disorder and bond
products, and the products determine the spin pair.

For existence, periodic joint laws have subsequential local limits by
tightness of the Gaussian marginals and compactness of the product
space of spins. One can periodically extend the torus data for this
argument. Each limit has the required disorder marginal and is
translation invariant. Consistency of products around every finite
cycle passes to the limit and gives a spin pair by integration along
paths. Each finite-flip inequality is closed in the local variables
and holds eventually for the corresponding torus. Thus the pair is a
ground-state pair, proving existence and convergence of the whole
sequence. Truncating a fixed Hermite polynomial by Gaussian
integrability now gives, for each fixed window character and index,
\begin{equation}\label{eq:coefficient}
 \lim_{L\to\infty}\widehat f_0(\gamma)=\widehat f_\infty(\gamma).
\end{equation}
In particular the vanishing rule of \eqref{eq:parity} carries over to
the infinite lattice.

\section{Reducing the comparison to a spatial estimate}\label{sec:reduction}

Write \(\cA_x(D)\) for the edges whose tails are within distance \(D\)
of \(x\), using the ambient geometry of the field in question.
We separate Hermite indices of degree at most \(k\) into those
supported on \(\cA_0(D)\) and those with a more distant mark.

\begin{theorem}[Spatial bound]\label{th:spatial}
With \(a,\lambda\) as in Theorem~\ref{th:comparison}, take \(b<L/4\),
\(\varnothing\ne A\subset W_b\) of even cardinality, \(k\ge1\) an
integer and \(2\le D\le L/4\). For the character \(f_0\) on the torus,
\begin{equation}\label{eq:spatial}
 \sum_{\substack{|\gamma|\le k\\
                 \supp\gamma\not\subset\cA_0(D)}}
  |\widehat f_0(\gamma)|^2
 \le C\exp\left\{Ck\log(C(k+b))-c\frac{\log D}{k^a}\right\}.
\end{equation}
The same bound holds for \(f_\infty\) at every \(D\ge2\).
The constants depend only on \(d,\lambda\).
\end{theorem}

It suffices to prove the torus assertion. For any fixed \(b,A,D,k\),
each finite list of indices in the infinite sum eventually embeds
faithfully in the torus. Use \eqref{eq:coefficient} for that list,
then take the supremum over finite lists. This proves the infinite
assertion with the same constants, so that it applies at each choice of
the parameters when the window or cutoff is allowed to grow.

\subsection{The local coefficients}

\begin{lemma}\label{lem:local}
For \(D=D_L\), \(b+2\le D\), and the characters of
Theorem~\ref{th:spatial}, we have for all sufficiently large \(L\)
\begin{equation}\label{eq:local}
 \sum_{\substack{|\gamma|\le k\\ \supp\gamma\subset\cA_0(D)}}
 |\widehat f_0(\gamma)-\widehat f_\infty(\gamma)|^2
 \le C_d\sqrt{kD^d/L}.
\end{equation}
\end{lemma}

\begin{proof}
This is Kuang's local comparison~\cite[\S2]{Kuang}, which extends
the single-bond argument of Pei~\cite[Lemma~2]{link} to products.
Use a cube \(P\) of side \(R=\lfloor L/4\rfloor\) and anchors \(x\)
in its central half. The edges of \(\cA_x(D)\) and the observation
window are internal to \(P\) for large \(L\). With \(f_x^+\) the
same character at the plus-pinned optimum in \(P\), put
\[
 h_x=\E[f_x\mid J_{\cA_x(D)}],\qquad
 l_x=\E[f_x^+\mid J_{\cA_x(D)}],\qquad
 g_x=h_x-l_x,\qquad w_x=T_{1/k}g_x .
\]
All four functions depend only on the local Gaussian vector.
Since \(|g_x|\le2\), differentiation of the Gaussian convolution in
any unit direction \(v\) bounds \(|\partial_v w_x|\) by
\[
 2(e^{2/k}-1)^{-1/2}\E|v\cdot Z|\le C\sqrt k .
\]
This estimate is independent of the number of coordinates.

Vertex signs inside \(P\), extended by plus outside, multiply both
conditional expectations by the same character of the signs. Indeed
the integrated couplings have invariant product law and the gauge
preserves the pins. Smoothing commutes with coordinate signs and makes
the resulting identity valid everywhere by continuity. Taking the
vertex signs from the respective optimizers thus gives
\[
 w_x(K_{\cA_x(D)})=f_x w_x(J_{\cA_x(D)}),\qquad
 w_x(K^+_{\cA_x(D)})=f_x^+ w_x(J_{\cA_x(D)}).
\]
In the first equality the signs need only match the torus optimizer
on the interior vertices, since the arguments are internal.

Apply \eqref{eq:pins} to \(G(K)=\sum_x w_x(K_{\cA_x(D)})\).
Each coordinate occurs in at most \(C_d D^d\) summands. Hence
Cauchy--Schwarz over \(O(R^d)\) anchors bounds the Lipschitz constant
by \(C_d\sqrt{kR^dD^d}\). The torus optimum selects one of the
pinned solutions on \(P\). Therefore
\[
 \big|\E G(K)-\E G(K^+)\big|
 \le C_d R^{(d-1)/2}\sqrt{kR^dD^d}.
\]
By the preceding identities, the difference inside the absolute
value equals
\[
 \sum_x\langle h_x-l_x,w_x\rangle
 =\sum_x\langle g_x,T_{1/k}g_x\rangle
 \ge e^{-1}\sum_x\|\Pi_{\le k}g_x\|_2^2 ,
\]
where \(\Pi_{\le k}\) projects onto degrees at most \(k\) in the
local coordinates. The inequality follows from the Hermite
multipliers. Dividing by the number of anchors gives an average
squared projection error at most \(C_d\sqrt{kD^d/L}\).

Now put the same cube inside a larger torus, keeping \(R,D\) fixed.
The functions \(l_x\) and the local coordinate sets are identical.
The same bound holds for the new errors against \(l_x\). Applying
\(\|v-w\|^2\le2\|v-z\|^2+2\|w-z\|^2\) with \(z=\Pi_{\le k}l_x\)
and averaging bounds the difference of the two torus projections.
This difference has the same norm at every anchor by translation
invariance. Conditional expectation onto the local coordinates
retains precisely the coefficients supported there. There are only
finitely many such indices through degree \(k\). Letting the larger
torus tend to infinity and using \eqref{eq:coefficient} proves
\eqref{eq:local}.
\end{proof}

\subsection{From characters to arbitrary deterministic tests}

\begin{proof}[Proof of Theorem~\ref{th:comparison} assuming Theorem~\ref{th:spatial}]
For a single character, take \(D=D_L\). The local terms through
degree \(k\) are controlled by \eqref{eq:local}, with
\(\sqrt{kD^d/L}\le\sqrt{k}\,L^{-3/8}\).
For the other terms through degree \(k\), use \eqref{eq:spatial}
separately on the torus and the infinite lattice. Since
\(\log D_L\ge c_d\log L\) for large \(L\), the resulting sum is
bounded by the first term of \eqref{eq:comparison} up to constants.
For degrees above \(k\) the squared multiplier is at most \(e^{-2uk}\),
and each unsmoothed function has squared norm at most one.

To keep these bounds independent of the number of patterns, pull
a general test \(f\) back to the spins in \(W_b\) and expand in
characters for the uniform sign measure,
\[
 f(X(\sigma))=\sum_{\substack{A\subset W_b\\ |A|\ {\rm even}}}
 c_A\prod_{v\in A}\sigma_v,\qquad
 \sum_A c_A^2\le1 .
\]
Global flip symmetry removes the odd characters. The constant
character gives zero difference. For distinct even sets the Hermite
supports on the torus are disjoint by \eqref{eq:parity}, and the
same holds on the infinite lattice by \eqref{eq:coefficient}.
On \(\cA_0(D)\) the two boundary conventions agree, so the squared
local error of the sum is the sum of the squared local errors weighted
by \(c_A^2\). For the distant terms and for the higher degrees, first
use orthogonality within each space, then take the difference using
the squared triangle inequality. This avoids any identification of
parities across wrap edges. The preceding estimates now hold uniformly
over the deterministic tests, as required.
\end{proof}

\section{A covariance bound independent of the volume}\label{sec:covariance}

We now prove the spatial estimate. We will place a cube around one
group of marks and test what its exterior can detect. A single group
can occur with many exterior configurations of the other marks.
Bounding the covariance for the entire family at once will prevent
the estimate from growing with the volume.

Fix \(A,b,k\) as in Theorem~\ref{th:spatial}. Consider all
\((x,\gamma)\) with \(\partial\gamma=x+A\), \(|\gamma|\le k\).
Split the support of \(\gamma\) into connected components by vertex
incidence, keeping the multiplicities. Let \(\alpha\) be the union
of components meeting \(x+A\). This part is nonempty, and its tails
are within distance \(b+k+1\) of the anchor \(x\). The other components
give a set \(S\) of nonempty closed indices. Thus
\(\gamma=\alpha+\sum_{\beta\in S}\beta\). For any nonempty \(T\subseteq S\),
\[
 \prod_{\beta\in T}H_\beta(K)
 = H_{\sum_{\beta\in T}\beta}(J)
\]
by closed parity and disjoint supports. This product has mean zero.

Use the Wick polynomial of the list consisting of \(H_\alpha(K)\)
and the individual \(H_\beta(K)\), \(\beta\in S\), in the sense of
Lukkarinen and Marcozzi~\cite[Definition~3.1, (3.2)]{LM}.
Their recursion subtracts the expectation of each nonempty subproduct
times the Wick polynomial of the complementary list. All moments
exist here. A list consisting only of closed components has Wick
polynomial equal to its ordinary product, since every nonempty
subproduct has mean zero. Thus only subproducts containing the first
entry contribute to the subtraction, giving
\begin{equation}\label{eq:wick}
 \begin{aligned}
 W_{x,\alpha,S}
 &= H_\alpha(K)\prod_{\beta\in S}H_\beta(K)\\
 &\quad-\sum_{T\subseteq S}
 \E\left[H_\alpha(K)\prod_{\beta\in T}H_\beta(K)\right]
 \prod_{\beta\in S\setminus T}H_\beta(K).
 \end{aligned}
\end{equation}
The term \(T=S\) subtracts the mean. The other corrections are
centered and depend only on the original \(J\)'s at closed components.
They remove contributions from nonzero means when several terms
share a closed component.

For a related covariance summation using Wick polynomials,
Lukkarinen, Marcozzi and Nota~\cite[Theorem~4.1, (4.1)]{LMN}
assume \(\ell^1\) clustering of the field through twice the order
under consideration. We obtain the following bound directly from
closed parity and the variance and moment inequalities on the cone.

\begin{lemma}\label{lem:covariance}
For any real deterministic coefficients on this family,
\begin{equation}\label{eq:covariance}
 \left\|\sum_{x,\alpha,S} c_{x,\alpha,S}W_{x,\alpha,S}\right\|_2
 \le (C_d(k+b))^{C_d k}
 \left(\sum_{x,\alpha,S} c_{x,\alpha,S}^2\right)^{1/2}.
\end{equation}
\end{lemma}

\begin{proof}
For \(0\le r\le k\), let \(M_r\) be the least constant valid in
\eqref{eq:covariance} in place of the displayed factor when
\(|\gamma|\le r\) and the norm on the left runs over all
\(L^p\) with \(2\le p\le 2(1+1/k)^{k-r}\). Set \(M_0=0\).
For a sum \(U\) on the left, centering and \eqref{eq:moment} on the
torus cone give
\[
 \|U\|_p\le C\left(\sum_i\|\partial_i U\|_p^2\right)^{1/2},
\]
since \(p\le 2e\). Here \(i\) ranges over edges and the derivatives
are of polynomials in \(K\), with the moments in \eqref{eq:wick}
held fixed. We separate two contributions.

\paragraph{Derivatives in \(\alpha\).}
For fixed \(i,x,\alpha\) with \(\alpha_i>0\), only the first term
in \eqref{eq:wick} contributes. The result after summing over \(S\) is
\[
 \sqrt{\alpha_i}H_{\alpha-\delta_i}(K)
 \sum_S c_{x,\alpha,S}\prod_{\beta\in S}H_\beta(J).
\]
The sum over \(S\) has squared \(L^2\) norm
\(\sum_S c_{x,\alpha,S}^2\), since each combined index determines its
connected components uniquely. H\"older at \(2p,2p\) and
\eqref{eq:polynomial} on each factor bound the \(L^p\) norm by
\[
 (Ck)^{Ck}\sqrt{\alpha_i}
 \left(\sum_S c_{x,\alpha,S}^2\right)^{1/2}.
\]
The factors need not be independent. For fixed \(i\), the possible
\(x\)'s are within \(b+k+1\) of its tail. Each \(\alpha\) can be
specified by at most \(k\) marked edges within the same radius of \(x\).
The number of choices for \((x,\alpha)\) is therefore bounded by
\((C_d(k+b))^{C_d k}\). Apply Cauchy--Schwarz to this list and sum
the squared bounds over \(i\), using \(\sum_i\alpha_i\le k\).
After taking square roots the resulting contribution is at most
\(M_* \|c\|_2\) for \(M_*=(C_d(k+b))^{C_d k}\) with an enlarged constant.

\paragraph{Derivatives in a closed component.}
If \(\beta\in S\) and \(\beta_i>0\), the correction terms with
\(\beta\in T\) have zero derivative. Grouping the remaining terms gives
\[
 \partial_i W_{x,\alpha,S}
 =\sqrt{\beta_i} H_{\beta-\delta_i}(K)
 W_{x,\alpha,S\setminus\{\beta\}} .
\]
Fix \(i,\beta\) with \(|\beta|=j\). Removing \(\beta\) is injective
on the subfamily containing it and preserves the required boundary
and the part \(\alpha\). Sum over this subfamily first. H\"older with
exponents \((k+1)p\) and \((1+1/k)p\) for the product in \(L^p\)
bounds its contribution by
\[
 \sqrt{\beta_i}(Ck)^{Cj} M_{r-j}
 \left(\sum_{x,\alpha,S:\,\beta\in S}c_{x,\alpha,S}^2\right)^{1/2}.
\]
Indeed the first factor uses \eqref{eq:polynomial} at exponent
\(O(k)\), and \((1+1/k)p\le2(1+1/k)^{k-r+j}\).
For each \(i,j\), there are at most \((C_d k)^{C_d j}\) choices of
\(\beta\), since connectivity puts its tails within \(j+1\) of the
tail of \(i\). Use Cauchy--Schwarz over these choices, then sum
squares over \(i\). For each coefficient the multiplicity factor
sums to at most \(\sum_{\beta\in S}|\beta|\le k\). Take square roots
and sum over \(j\).

Combining these two bounds and increasing constants gives
\[
 M_r\le M_*+\sum_{j=1}^r(C_d k)^{C_d j}M_{r-j}.
\]
In an expansion of the recurrence, the successive decrements compose
some \(s\le r\) and their factors multiply to at most
\((C_d k)^{C_d s}\). There are at most \(2^s\) compositions, and
\(M_*\) occurs only once on each branch. This proves
\eqref{eq:covariance}.
\end{proof}

\section{What a boundary reveals about an isolated group}\label{sec:entropy}

Here a group can contain several connected components. Fix a nonempty
closed index \(\beta\) of degree \(q\le k\), distinguish one tail,
and write \(\beta_z\) for the translation taking that tail to \(z\).
Distances between sets below are minimum distances between their
locations, with a vertex identified with its own location.

\begin{lemma}\label{lem:group}
Let \(p>1\), \(\theta=1-1/p\) and \(32\le R\le L/4\) an integer.
If the diameter of the tails of \(\beta\) is at most \(R/32\), then
\begin{equation}\label{eq:group}
 \sum_{z\in\T_L^d}\ 
 \sum_{\substack{\partial\gamma=A,\ |\gamma|+q\le k\\
 \dist(\supp\beta_z,\{0\}\cup\supp\gamma)>8R}}
 |\widehat f_0(\beta_z+\gamma)|^2
 \le (C_{d,p}(k+b))^{C_{d,p}k}R^{-\theta}.
\end{equation}
\end{lemma}

\begin{proof}
Let \(P\) be a cube of side \(R\), let \(B\) consist of all edges
meeting \(P\), and put \(Y=J_{B^c}\). Denote by \(\tau\) the spins
of the torus optimizer at the exterior neighbors of \(P\), choosing
a measurable representative of the pair. Conditional entropy in nats
satisfies
\[
 H(\tau\mid Y)\le C_d R^{d-1}.
\]
Given \(Y,\tau\) one can recover all of \(K_{B^c}\) almost surely.
Indeed changes of the remaining exterior spins affect only the
\(B^c\) score. The exterior restriction therefore maximizes that
score given \(\tau\), and distinct exterior product vectors have
distinct scores almost surely, simultaneously for all choices of pins.

For now fix \(z\) with \(U_z=\supp\beta_z\subset B\). Write
\(h_z=H_{\beta_z}(J)\) and \(\bar h_z=\E[h_z\mid Y,\tau]\).
Take the family of \((x,\gamma)\) of Section~\ref{sec:covariance}
with \(\supp\gamma\subset B^c\) and \(|\gamma|+q\le k\).
For its corresponding \((x,\alpha,S)\),
\begin{equation}\label{eq:exterior}
 \widehat f_x(\beta_z+\gamma)
 =\E[h_z H_\gamma(K)]
 =\E[\bar h_z W_{x,\alpha,S}].
\end{equation}
The first equality is \eqref{eq:parity}, using closedness of
\(\beta_z\) and disjoint supports. The correction in \eqref{eq:wick}
is measurable in \(Y\) alone by closed parity. It is orthogonal to
\(h_z\), which is centered and independent of \(Y\). The whole
polynomial \(W_{x,\alpha,S}\) is measurable in \(Y,\tau\), proving
the second equality. By taking the supremum over all unit vectors
of coefficients in \eqref{eq:exterior} and applying
Lemma~\ref{lem:covariance},
\begin{equation}\label{eq:dual}
 \sum_{x,\gamma}|\widehat f_x(\beta_z+\gamma)|^2
 \le (C_d(k+b))^{C_d k}\E\bar h_z^{\,2}.
\end{equation}

\paragraph{Information averaged over placements.}
Let \(z\) range over the central half of \(P\). There are
\(N\ge c_d R^d\) such placements, and the diameter assumption makes
all \(U_z\) internal to \(P\). Put
\(I_z=I(J_{U_z};\tau\mid Y)\), the conditional mutual information.
For disjoint \(U_z\) the vectors \(J_{U_z}\) are independent given \(Y\).
The chain rule then bounds the sum of their individual informations
by the information of the whole list about \(\tau\) given \(Y\),
hence by \(H(\tau\mid Y)\). In fact, conditioning also on earlier
vectors in the chain can only increase each term by this independence.
A translate intersecting a given support is determined by a pair of
edges of the shape, so each support intersects at most \(q^2\)
others. Greedily coloring the intersection graph and applying the
disjoint bound in each color gives
\begin{equation}\label{eq:information}
 \sum_z I_z\le C_d q^2 R^{d-1}.
\end{equation}

Let \(P_0\) denote the Gaussian law of \(J_{U_z}\), and \(Q\) its
conditional law given \(Y,\tau\). Almost surely \(Q\ll P_0\), since
\(Y\) is independent of \(J_{U_z}\) and \(\tau\) takes finitely many
values. With \(\rho=dQ/dP_0\), put
\(D_{\rm KL}(Q\Vert P_0)=\int \log\rho\,dQ\).
Its expectation is \(I_z\). Using
\(\E_{P_0} h_z=0\) and factoring \(\rho-1\) into the difference
and sum of square roots, Cauchy--Schwarz gives
\[
 |\E_Q h_z|^2\le
 2(\E_Q h_z^2+\E_{P_0} h_z^2)
 \min\{2,D_{\rm KL}(Q\Vert P_0)\}.
\]
Indeed Jensen gives
\(\int\sqrt\rho\,dP_0\ge\exp(-D_{\rm KL}(Q\Vert P_0)/2)\).
Consequently \(\int(\sqrt\rho-1)^2\,dP_0\) is bounded by the
displayed minimum.

Take expectations and use H\"older with \(p,p/(p-1)\).
Conditional Jensen bounds the \(L^p\) norm of \(\E_Q h_z^2\) by
\(\|h_z\|_{2p}^2\). The minimum is bounded by two and has expectation
at most \(I_z\), so its \(L^{p/(p-1)}\) norm is at most \(2^{1/p}I_z^\theta\).
Using \eqref{eq:polynomial} now yields
\[
 \E\bar h_z^{\,2}\le C\|h_z\|_{2p}^2 I_z^\theta
 \le (C_p k)^{Ck} I_z^\theta .
\]
By concavity and \eqref{eq:information}, the average of \(I_z^\theta\)
over the \(N\) placements is at most \((C_d q^2/R)^\theta\).

\paragraph{Exchanging the reference point.}
In \eqref{eq:dual} retain only terms for which every tail of
\(\gamma\) and \(x\) are farther than \(8R\) from all tails of
\(\beta_z\). This already forces every edge of \(\gamma\) outside
\(B\). For each fixed central \(z\), translate the term by \(-x\).
The map
\[
 (x,\gamma)\ \longmapsto\ (z-x,\ \gamma\text{ translated by }-x)
\]
is a bijection onto the indices in \eqref{eq:group}, and torus
translation invariance preserves each coefficient. Hence the restricted
left side of \eqref{eq:dual} equals the entire left side of
\eqref{eq:group} for each such \(z\). Averaging \eqref{eq:dual} over
these placements and absorbing the powers of \(q\le k\) proves the
lemma.
\end{proof}

\section{Finding and counting isolated groups}\label{sec:tree}

\begin{proof}[Proof of Theorem~\ref{th:spatial}]
Choose \(p>\lambda/(\lambda-d)\) depending only on \(d,\lambda\),
so that \(\theta\lambda>d\) in Lemma~\ref{lem:group}.
For an index \(\gamma\) contributing to the torus sum in
\eqref{eq:spatial}, we may suppose \(\partial\gamma=A\) by
\eqref{eq:parity}. Represent its \(m=|\gamma|\le k\) marks by
labeled points at their tails, with repetitions allowed, and add a
distinguished root at the origin.

Start with one component for each point, including the root. Process
all pairs in order of increasing distance, breaking ties arbitrarily.
Whenever a pair joins distinct components, merge them and add the
joining edge to a tree. Immediately before this merge every pair from
either component to its complement has distance at least the current
joining distance \(\ell\). Otherwise the two endpoints would already
have been joined. Assign to the joining edge the integer weight
\[
 r=\left\lceil\log_2\max(1,\ell)\right\rceil.
\]
Write \(w(C)\) for the total weight already in a component \(C\).

Fix an integer \(t\ge\lceil\log_2(128(k+b+1))\rceil\).
We select a component \(C\) just before it merges if it does not
contain the root and
\begin{equation}\label{eq:select}
 r>\lambda w(C)+t+6 .
\end{equation}
For such a component set \(w=w(C)\) and
\(R=\lceil2^{\lambda w+t}\rceil\). Its diameter is at most
\(k2^w\le R/32\) by following paths in its tree. The joining distance
is greater than \(2^{\lambda w+t+5}>8R\), giving separation from all
other marks and the root. In particular \(R\le L/4\), since the
periodic distance is at most \(L/2\). All marks of a repeated edge
are together because coincident points merge at distance zero.

Let \(\beta\) be the multi-index of the selected component. Its marks
share no vertices with the remaining marks, and no endpoint lies in
\(A\), since \(A\subset W_b\) and \(8R>b+1\). The identity
\(\partial\gamma=A\) implies \(\partial\beta=\varnothing\).
Consequently the separation, diameter and parity conditions of
Lemma~\ref{lem:group} hold for \(\beta\) and \(\gamma-\beta\).

\paragraph{When no component is selected.}
In this case each component \(C\) of \(q\) marks that does not
contain the root satisfies
\begin{equation}\label{eq:weight}
 w(C)\le\frac{q^a-1}{\lambda+1}(t+6).
\end{equation}
This is immediate for a singleton. At a merge of two such components
of sizes \(q_1\le q_2\) and weights \(w_1,w_2\), failure of
\eqref{eq:select} for the first bounds the new weight by
\((\lambda+1)w_1+w_2+t+6\). The induction follows from
\[
 (q_1+q_2)^a\ge(\lambda+1)q_1^a+q_2^a .
\]
Indeed \((1+s)^a-s^a\) increases for \(s\ge1\) and has value
\(2^a-1=\lambda+1\) at one.

When \(C\) attaches to the component containing the root, the increase
in the latter's weight is at most
\((\lambda+1)w(C)+t+6\le q^a(t+6)\).
These attached components partition the marks, and their sizes
satisfy \(\sum q^a\le k^a\). The final tree has weight at most
\(k^a(t+6)\), and every mark is within distance \(k2^{k^a(t+6)}\)
of the root.

\paragraph{Counting the selected components.}
For a selected component of \(q\) marks and weight \(w\), count its
possible shapes up to translation with one distinguished mark.
Specify a labeled tree, the weights on its edges summing to \(w\),
the coordinate directions of the \(q\) marked lattice bonds and the
offset of each child from its parent. A tree edge of weight \(r\)
allows at most \(C_d 2^{dr}\) offsets, including coincident tails
when \(r=0\). There are at most \(q^{O(q)}\) choices of rooted tree
and at most \(\binom{w+q}{q}\) weight assignments by weak
composition. Thus the number of shapes is bounded by
\[
 (C_d k)^{C_d k}\,2^{dw}\binom{w+q}{q},
\]
also for \(q=1\). We use only shapes that satisfy the conditions of
Lemma~\ref{lem:group}. Each such shape already includes all
translations and all admissible remaining marks in \eqref{eq:group}.
Its bound contains the factor
\(R^{-\theta}\le 2^{-\theta(\lambda w+t)}\).
For each \(q\) the sum over the tree weights is controlled by
\[
 \sum_{w\ge0} 2^{-(\theta\lambda-d)w}\binom{w+q}{q}
 =\left(1-2^{-(\theta\lambda-d)}\right)^{-q-1}.
\]
Summing over \(1\le q\le k\), the total squared mass of indices
with at least one selected component is at most
\[
 (C_{d,\lambda}(k+b))^{C_{d,\lambda}k}2^{-\theta t}.
\]
Counting an index several times is harmless.

Finally choose \(t=\lfloor(\log_2 D)/(4k^a)\rfloor\).
When this meets the lower bound on \(t\),
\(\log_2 k+k^a(t+6)<4k^a t\le\log_2 D\).
A mark beyond \(D\) therefore forces a selection, proving
\eqref{eq:spatial} with adjusted constants. If \(t\) falls below
the lower bound, then \((\log D)/k^a=O(\log(C(k+b)))\).
The right side of \eqref{eq:spatial} can then be made at least one,
and Parseval suffices. The passage to infinite volume was given
after the theorem.
\end{proof}

\section{Noise times and window size}

\begin{proof}[Proof of Corollary~\ref{cor:windows}]
Take \(k=\lceil(\log L)^\eta\rceil\). Under the hypothesis of
part~2, \(b+2\le D_L\) eventually, and
\[
 k\log(C(k+b))=o((\log L)^{1-a\eta}).
\]
The negative term in the first exponent in \eqref{eq:comparison}
has magnitude at least \(c'(\log L)^{1-a\eta}\) for some \(c'>0\).
The middle term tends to zero, and \(uk\to\infty\), proving part~2.

For a fixed window apply part~2 to each pattern indicator. As in
Kuang~\cite[\S3]{Kuang}, we can remove the noise on the infinite
side for each fixed function \(f_\infty\). Indeed
\[
 \|T_u f_\infty-f_\infty\|_2^2
 =\sum_\gamma(1-e^{-u|\gamma|})^2|\widehat f_\infty(\gamma)|^2
 \longrightarrow0
\]
by dominated convergence. For independent noises conditional on \(J\),
joint probabilities factor, and products of a fixed number of
probabilities converge in \(L^2\) by telescoping. This proves part~1.

For part~3, there are at most \(2^{(2b+1)^d}\) possible patterns,
since every pattern comes from an assignment of the window spins.
The triangle inequality in \(L^2\) gives
\[
 \left(\E\|\mu_{L,b}^u-\mu_{\infty,b}^u\|_{\TV}^2\right)^{1/2}
 \le \tfrac12\,2^{(2b+1)^d}\cE(L,b,u)^{1/2}.
\]
Here \(b^d=o(uk)\), so the logarithm of the pattern count is
\(o(uk)\), and the hypothesis of part~2 holds. Since
\(1-a\eta>\eta\) and \(u\to0\), the factor from the count is absorbed
by each of the three terms after taking square roots in
\eqref{eq:comparison}. This proves the mean-square assertion and
hence convergence in expectation.
\end{proof}

\paragraph{Limits of recovery.}
For growing windows the argument supplies no uniform estimate for
removing the noise from the infinite-volume law. At \(u=0\) the
last term of \eqref{eq:comparison} is one. The spatial estimate
controls distant marks at bounded degree and leaves open how much
mass can move to arbitrarily high degrees. Thus this argument does
not determine whether the three-dimensional periodic metastate
is concentrated on one ground-state pair, or how many pairs it
supports.
\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}